\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,booktabs,array}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{173955}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SLg}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sym}{Sym}

\allowdisplaybreaks[2]
\newcommand{\BB}{\mathbb B}
\newcommand{\et}{\'etale}
\newcommand{\norm}{\operatorname{Nrd}}
\newcommand{\ve}{\varepsilon}
\title[Exceptional collections on fake projective planes]{The Galkin--Katzarkov--Mellit--Shinder Conjecture\\for Fake Projective Planes}
\author{Dongzhe Zheng}
\date{}
\hypersetup{pdftitle={The Galkin\textendash{}Katzarkov\textendash{}Mellit\textendash{}Shinder Conjecture for Fake Projective Planes}}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\begin{abstract}
Each of the $100$ complex fake projective planes admits an exceptional collection of three line bundles. On the $92$ planes whose canonical class is divisible by three, we construct an acyclic cube root of the canonical bundle. This proves the surface case of the 2013 conjecture of Galkin, Katzarkov, Mellit and Shinder. On the remaining eight planes we factor the canonical bundle into three acyclic line bundles of numerical degree one. The proof combines a pole estimate on the Drinfeld upper half-space with descent and multiplication of sections on finite covers. Each plane thus has a nonzero admissible subcategory with vanishing Hochschild homology.
\end{abstract}
\maketitle
\section{Introduction}
A fake projective plane is a smooth complex projective surface $X$
with the Betti numbers of $\PP^2$ which is not isomorphic to $\PP^2$.
Mumford constructed the first example in 1979 by $2$-adic uniformization
\cite{mumford}. The arithmetic classification of Prasad and Yeung
\cite{py} and the enumeration of Cartwright and Steger \cite{cs} give
exactly $100$ isomorphism classes, in $50$ pairs exchanged by complex
conjugation.

On $\PP^2$ Beilinson's collection \cite{beilinson}
$(\OO(-2),\OO(-1),\OO)$ generates the entire bounded derived category
of coherent sheaves. A fake projective plane cannot admit a full
exceptional collection, since its Picard group has torsion. In
\emph{Minifolds and phantoms} \cite{gkms}, Galkin, Katzarkov, Mellit
and Shinder proposed that three exceptional line bundles might still
account for all the Hochschild homology. The canonical class is divisible
by three in the Picard group for $46$ of the $50$ pairs. For these we
use one line bundle three times. For the other four pairs we use three
bundles of the same numerical degree.

We use additive notation for line bundles, including in cohomology
groups. Thus $3L$ is the third tensor power, whereas $L^2$ denotes the
intersection number. The canonical class is ample, $K_X^2=9$, and
$p_g=h^0(K_X)=q=h^1(\OO_X)=0$. The numerical divisor group is generated
by a positive class $h$ with $h^2=1$ and $K_X\equiv3h$. The degree of
a divisor is its intersection with $h$. We call a bundle acyclic when
all its cohomology groups vanish.

An object is exceptional if its graded endomorphism space is spanned
by the identity in degree zero. A sequence of exceptional objects is an
exceptional collection if all graded morphisms from a later object to
an earlier one vanish. Every line bundle on $X$ is exceptional since
$p_g=q=0$.

\begin{theorem}\label{main}
On every fake projective plane $X$ there exist acyclic line bundles
$A_1,A_2,A_3$ of degree one such that $A_1+A_2+A_3=K_X$. If $K_X$
is divisible by three in $\Pic X$, we can take $A_1=A_2=A_3$.
In particular
\[
             (\OO_X,-A_1,-A_1-A_2)
\]
is an exceptional collection in $D^b(\operatorname{Coh} X)$.
\end{theorem}

The three backward Ext spaces in the displayed collection are the
cohomologies of $A_1,A_2$ and $K_X-A_3$. Thus the last assertion
follows by Serre duality.
By Riemann--Roch a line bundle $A$ of degree $d$ has
$\chi(A)=1+d(d-3)/2$. Its only integral zeros are $1$ and $2$,
so the differences of the degrees of three lines in an exceptional
collection must be $1,1$ on consecutive pairs and $2$ on the outer pair.
For a bundle of degree one, acyclicity is therefore equivalent to
\begin{equation}\label{good}
                  h^0(A)=h^0(K_X-A)=0.
\end{equation}
For $3L=K_X$ the single condition $h^0(2L)=0$
suffices, since a nonzero section of $L$ has a nonzero square. When
$3L$ differs from $K_X$ by torsion, the numerical polynomial stays
the same but the space of sections dual to $H^2(L)$ changes.

The equal-step assertion answers \cite[Conjecture 3.1]{gkms} in
dimension two. The numerical version for the other planes is motivated
by \cite[Conjecture 2]{ly}. The order-$21$ case was proved in \cite{gkms,keum} and
further results for planes with automorphisms appear in \cite{gks}.
Lai and Yeung \cite[Main Theorem and Table~1]{ly} established the
equal-step assertion for fifteen pairs. In the numbering of
\S\ref{classification}, these are
$7,10,22$--$24$, $27$--$29$, $32$--$35$, $38,41,46$.
Theorem~\ref{main} covers all forty-six pairs admitting a cubic root
and gives a triple on the other four pairs.

Fakhruddin \cite[Theorem~4.1]{fakh} treated
three planes by $2$-adic uniformization. We extend this method to a
normal cover that retains the entire local unit group at the uniformizing
place. A linear action on projective space then gives descent of a
specified cubic root. For the four pairs where divisibility
fails, the obstruction to taking a root survives as a character on a
common cover. The last two sections use this same character to choose
three summands of $K_X$.

\subsection{The orthogonal category}
Write $\mathcal A_X$ for the right orthogonal of the collection in
Theorem~\ref{main}. Its vanishing Hochschild homology makes it an
$H$-phantom in the terminology of \cite{gkms}. The following computation
also identifies what would be required for it to be a quasiphantom,
that is, for its Grothendieck group to be finite.

\begin{corollary}
The category $\mathcal A_X$ is nonzero and admissible, and
$HH_\bullet(\mathcal A_X)=0$. There is a split exact sequence
\[
 0\longrightarrow \operatorname{CH}_0(X)^0\longrightarrow
 K_0(\mathcal A_X)\xrightarrow{\det}\Pic(X)_{\rm tors}
 \longrightarrow 0 ,
\]
where $\operatorname{CH}_0(X)^0$ is the group of zero-cycles of degree
zero modulo rational equivalence. In particular $\mathcal A_X$ is a
quasiphantom if and only if the degree map on $\operatorname{CH}_0(X)$
is an isomorphism.
\end{corollary}
\begin{proof}
An exceptional collection on a smooth projective variety generates an
admissible subcategory. By Hochschild--Kostant--Rosenberg, the Hochschild
homology of $X$ has dimension three, all in degree zero. Additivity for
semiorthogonal decompositions \cite{kuz} gives the asserted vanishing.

Write $E_0,E_1,E_2$ for the three bundles, of degrees $0,-1,-2$.
The induced splitting of $K_0(X)$ identifies $K_0(\mathcal A_X)$ with
the common kernel of $\chi(E_i,-)$, since their restrictions to the
three exceptional classes have unitriangular matrix. By Riemann--Roch
\[
 \chi(E_i,\xi)=\chi(\xi)+i\,c_1(\xi)\cdot h+
                       \tfrac12 i(i-3)\operatorname{rk}(\xi).
\]
The three values vanish precisely when $\xi$ has rank zero, torsion
determinant and Euler characteristic zero. Here $\Pic(X)$ modulo torsion
is generated by $h$, by the exponential sequence and unimodularity.

By the filtration by codimension of support \cite[\S3]{go}, classes of
rank zero and trivial determinant form the subgroup generated by
skyscraper sheaves. The map $[p]\mapsto[\OO_p]$ from
$\operatorname{CH}_0(X)$ onto this subgroup is injective over $\QQ$
by the Chern character. Its kernel is therefore torsion, hence zero
by Roitman's theorem \cite{roitman}, as $\operatorname{Alb}(X)=0$.
The Euler characteristic on this subgroup is degree. Finally, every
torsion line bundle $T$ lifts to $[T]-[\OO_X]$, a torsion class by
the rational Chern character. This lift is unique among torsion
classes since the kernel is torsion-free, so it is additive.
This proves the splitting. Since $\Pic(X)_{\rm tors}$ is nonzero
and finite in every case \cite{cs,st}, both conclusions follow.
\end{proof}

\subsection{The classification and the cases of the proof}\label{classification}
We use the arithmetic classification of Prasad--Yeung \cite{py}, the
enumeration of Cartwright--Steger \cite{cs}, and Stover's numbering
\cite[Appendix]{st}. A number denotes one pair of complex conjugate
surfaces. We write $\mathcal C_j$ for the arithmetic class labelled
$C_j$ in the classification. All the conclusions are invariant under
field isomorphisms.
The table records the disjoint division of the proof. Divisibility
fails exactly in the last two rows \cite[Remark 1.6]{keum}.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}\toprule
Argument & Numbers & Pairs\\\midrule
Order $21$ \cite[Theorem 0.1]{keum}&7, 10, 46&3\\
Nine roots (\S\ref{nine})&36, 37&2\\
Principal subgroups (\S\ref{principal})&1--6, 14, 16, 18--20, 25, 30, 31, 39, 40, 47, 49&18\\
A second character (\S\ref{second})&22--24, 27--29&6\\
Reduction at $3$ (\S\ref{atthree})&15, 17, 21, 26, 48, 50&6\\
Reduction at $7$ (\S\ref{atseven})&8, 11--13&4\\
Dihedral action (\S\ref{dihedral})&9&1\\
Order $9$ (\S\ref{nineaut})&32, 38, 41&3\\
Triple covers (\S\ref{triple})&33--35&3\\
Three free subgroups (\S\ref{free})&42--44&3\\
A nonnormal subgroup (\S\ref{last})&45&1\\\bottomrule
\end{tabular}
\end{center}
For the first row the unique cubic root exists since there is no
$3$-torsion. In using the tables we identify the torsion in $\Pic X$
with the dual of the torsion in $H_1(X,\ZZ)$, by the exponential
sequence and the universal coefficient theorem.

\subsection{Two preliminary observations}
If $Y\to X$ is a connected abelian finite \et\ cover, then $q(Y)=0$
\cite[Lemma 2.1]{gks}. A nonzero eigenform $\alpha$ of degree one would
give a descending real class $\sqrt{-1}\alpha\wedge\bar\alpha$
of square zero having positive intersection with a K\"ahler class.
This contradicts $b_2(X)=1$. In particular, for any nonzero torsion
bundle $R$ one has
\begin{equation}\label{twisted}
         h^0(K_X+R)=1,\qquad h^j(K_X+R)=0\quad(j>0).
\end{equation}
Apply the observation to the cyclic cover of $R$, then use duality and
Riemann--Roch. It follows that every bundle of degree one has at most
one section up to scalars, since its cube is a torsion twist of $K_X$.
For the same reason, among degree-one bundles having a given cube at
most one can be effective. Proportional cubes have the same zero
divisor with the same multiplicities.

If $m>0$ sections of a line bundle on an integral smooth surface are
independent, their products span a space of dimension at least $2m-1$.
In a local trivialization at a smooth point take a basis $s_1,\ldots,s_m$
with strictly increasing initial monomials in a degree-lexicographic
order. The products $s_1s_i$ and $s_js_m$ for $1\le i\le m$ and
$2\le j\le m$ have distinct initial monomials.

\paragraph{Notation.}
We use $K_X$ for the canonical class of a surface $X$ and
$\Pic(X)[m]$ for the subgroup killed by $m$. The symbols $h^i(A)$
denote cohomology dimensions. We write $\ZZ/j$ for a cyclic group of
order $j$, $\widehat B$ for the character group of a finite abelian
group $B$, and $H^\perp\subset\widehat B$ for the annihilator of
$H\subset B$. Characters are written additively.

\section{Nine cubic roots}\label{nine}
Suppose $\Pic(X)[3]$ contains $A\simeq(\ZZ/3)^2$ and $3L=K_X$.
We prove that some member of $L+A$ has acyclic square. This applies
to 36 and 37, with first homology $\ZZ/3\times \ZZ/6$ \cite[Table 1]{st}.

Let $p:Y\to X$ be the abelian \et\ cover associated with $A$, with
group $G=\widehat A$. Its direct image of the structure sheaf is the
sum of the nine line bundles in $A$. If no member works, multiplication
by two permutes $A$, so we have nine sections of $2p^*L$, one in each
character. Their linear system gives a nondegenerate image
$W\subset\PP^8$ with faithful projective $G$-action. The
characters separate elements even projectively, and a nondegenerate
irreducible variety fixed pointwise is contained in a single
eigenspace. An image curve would have rational normalization since
$q(Y)=0$. But $\PGL_2(\CC)$ contains no $(\ZZ/3)^2$, as the centralizer
of an element of order three is a torus. Thus $W$ is a surface.

Write $h_W$ for the Hilbert function of its homogeneous coordinate
ring and $m=\deg W$. Cut by two successive general hyperplanes to
obtain an integral nondegenerate curve $C\subset\PP^7$ and a set of
$m$ points $D\subset\PP^6$. Taking a hyperplane section followed by
saturation can only decrease the Hilbert function of the quotient.
Kodaira vanishing and Riemann--Roch then give
\[
 27=h^0(Y,4p^*L)\ \ge h_W(2)\ \ge9+h_C(2)\ \ge17+h_D(2).
\]
The uniform position principle in characteristic zero puts $D$ in
linear general position, whence $m\ge7$ and $h_D(2)\ge\min(m,13)$.
For the latter inequality choose at most thirteen points. To separate
one, split the others into groups of size at most six and multiply
two hyperplanes avoiding the chosen point. Thus $7\le m\le10$.

The fixed divisor descends. After removing it the bundle is numerically
$p^*(aL)$ for $a=1$ or $2$. Resolve the base points equivariantly.
Each orbit of proper or infinitely near points has length nine.
If the multiplicities on these orbits are $b_j$ and the map has
degree $d$, we obtain
\[
               dm=9\bigl(a^2-\textstyle\sum b_j^2\bigr).
\]
The only possibility in the range found above is $m=9$, $1\le d\le4$.

Let $S$ be the minimal resolution of the normalization of $W$, and
$H$ the pullback of the hyperplane bundle. The $G$-action lifts.
After additional equivariant blowups we have $f:Y'\to S$ with free
$G$-action on $Y'$. Both $K_S$ and $H$ are linearized, the latter by
the original nine sections. Their pullbacks descend to $Y'/G$.
For a general member of the hyperplane system on $S$ of genus $g$,
adjunction gives
\[
             9\mid f^*K_S\cdot f^*H=d(2g-2-9).
\]
This member is the smooth model of $C$ and the restricted bundle of
degree nine has at least eight sections. Clifford's theorem excludes
speciality, so $g\le2$ by Riemann--Roch. Divisibility forces $g=1$.

Now $q(S)=0$ by pullback to $Y'$. Adjunction yields an effective
$Z\in|K_S+H|$ with $Z\cdot H=0$. Its support is exceptional over the
normalization. On each such irreducible curve $E$ one has $K_S E\ge0$
by adjunction and minimality. Thus $Z^2\ge0$, and negative definiteness
gives $Z=0$. Hence $-K_S=H$ is big and nef of square nine. By the
classification of surfaces $S$ is rational and then $S=\PP^2$,
$H=\OO(3)$. In particular the normalization is smooth.

Every base point had multiplicity one, as $\sum b_j^2<4$. The last
exceptional line in the base point resolution would have intersection
one with the moving system. The morphism already factors through the
normalization, where the hyperplane bundle is divisible by three.
Thus there are no base points and $d=a^2$. The action of a cyclic
subgroup of order three on $\PP^2$ linearizes on $\OO(1)$, by rescaling
a lift of its generator. Consequently $f^*\OO(1)$ descends to the
corresponding free quotient and $3\mid d$, contradicting $d=1$ or $4$.

\section{A vanishing theorem at level zero}\label{pole}
Let $k$ be a finite extension of $\QQ_p$, $\pi$ a uniformizer, $\FF_q$
its residue field and $\CC_p$ the completion of an algebraic closure of $k$. Write $\Omega$ for the analytic space
obtained from $\PP^2_{\CC_p}$ by deleting the $k$-rational lines.

\begin{lemma}\label{polelemma}
Suppose $\Delta\subset\PGL_3(k)$ is a torsion-free cocompact lattice.
On $\Delta\backslash\Omega$ let $3M\simeq K$ be a root whose pullback
to $\Omega$ is $\OO(-1)$ with the standard isomorphism
$\OO(-3)\simeq K_{\PP^2}$, up to a constant. Then $h^0(2M)=0$.
\end{lemma}
\begin{proof}
Suppose a nonzero section exists and cube it to a bicanonical form
$\eta$. The vertices of the Bruhat--Tits building are the homothety
classes of lattices in $k^3$. In coordinates adapted to any such
vertex write
\[
                 \eta=F(x,y)(dx\wedge dy)^2 .
\]
Take the norm of $F$ at the vertex Gauss point. This is independent
of the choice of coordinates. A matrix in $\GL_3(\OO_k)$ has Jacobian
a unit divided by the cube of a primitive linear form, of Gauss norm
one. The norm is $\Delta$-invariant. The vertex affinoid has irreducible
reduction, the plane minus the $\FF_q$-rational lines, and its
supremum norm is the Gauss norm. On the chart $z=1$ invert
representatives of the residue lines, requiring each inverse to have
norm at most one. Rational functions with these denominators are
dense and the assertion holds for each of them. By the identity
theorem \cite[Proposition 5.1]{alon} the norm of $F$ is nonzero.
There are finitely many vertex orbits. Take a maximizing vertex as
standard and rescale $\eta$ to give norm one there. This can be done
by a cube in $\CC_p^\times$, since nonzero Gauss norms belong to its
value group and $\CC_p$ is algebraically closed.

Reduction on that affinoid gives a nonzero rational section of
$\OO(-6)$, with possible poles only on the residue lines. Move one
of these to $x=0$. Use the weighted Gauss norms $|x|=|\pi|^t$,
$|y|=1$, $0\le t\le1$. At the adjacent vertex the coordinate change
$x=\pi x'$ gives
\[
                      |F|_1\le|\pi|^{-2}.
\]
The exponent $-2$ comes from the two copies of $dx$ in the
bicanonical trivialization. More precisely the coefficient at the
second vertex is $\pi^2F(\pi x',y)$ and has norm at most one by
maximality. The whole segment lies in the rational domain
\[
 |x|,|y|\le1,\qquad |ax+by+c|\ge|\pi|
       \quad ((a,b,c)\in\OO_k^3\ \text{primitive}).
\]
It suffices to impose these conditions modulo $\pi^2$, and the
domain is contained in $\Omega$. Approximate $F$ uniformly to error
less than one by a rational function $R$ whose denominator is a
product of the indicated linear forms. Then $\bar R=\bar F$ at zero
and $|R|_1\le|\pi|^{-2}$. For a denominator factor $ax+by+c$ the valuation along this
segment is
\[
    \min\{v_k(a)+t,v_k(b),v_k(c)\},\qquad v_k(\pi)=1 .
\]
The coefficients of this factor belong to $k$, so a change of slope
cannot occur for $0<t<1$. This is the reason for keeping the
denominator defined over $k$, even though the numerator has
coefficients in $\CC_p$.
The numerator has convex log norm, the maximum of finitely many affine
functions. At zero its right derivative is obtained by taking the
least exponent of $x$ among the terms of largest norm. Subtracting
the same expression for the denominator gives
\[
 \operatorname{ord}_{x=0}(\bar F)\log|\pi|
      =(\log|R|)'_{0+}\le -2\log|\pi|.
\]
Thus every order is at least $-2$. By the compatibility of the
root, $F$ is an analytic cube on the chart. Its root has norm one,
so $\bar F$ is a rational cube even in residue characteristic three.
All orders are multiples of three. In particular the bound $-2$
excludes a pole. An integral change of coordinates moves any
residue line to the line just treated, with the transition factor
for the bicanonical bundle. Thus no codimension-one pole remains.
The resulting regular nonzero
section of $\OO(-6)$ on the entire plane is impossible.
\end{proof}

\begin{proposition}\label{descent}
Suppose $k$ has no nontrivial cube roots of unity and a smooth
projective surface $X_{\CC_p}$ has a finite \et\ Galois cover with analytification
$\Delta\backslash\Omega$ as in Lemma~\ref{polelemma}. Then $X_{\CC_p}$ has
a root $3L=K_{X_{\CC_p}}$ with $h^0(2L)=0$.
\end{proposition}
\begin{proof}
The inverse of cubing on $(k^\times)^3$ extends to a homomorphism
$r:k^\times\to \CC_p^\times$ by divisibility. Thus $r(a)^3=a$ and
$r(a^3)=a$. The homomorphism
\[
          [g]\longmapsto r(\det g)^{-1}g
        \quad\text{from }\PGL_3(k)\text{ to }\SLg_3(\CC_p)
\]
is well defined, since $r(\det(bg))=b\,r(\det g)$ for each scalar
$b\in k^\times$. We need this homomorphism only on discrete groups of lifts, so
no continuity assertion is required. It linearizes $\OO(-1)$ compatibly with its cube.
The canonical
fiber at a line $\ell\subset \CC_p^{\,3}$ is $\ell^{\otimes3}\otimes(\det \CC_p^{\,3})^{-1}$.
First descend by $\Delta$. By \cite[Theorem 1 and proof of Theorem 2]{alon},
$\Omega$ is the topological universal cover and every analytic automorphism
of the quotient lifts to the normalizer of $\Delta$ in $\PGL_3(k)$.
Two such lifts differ by an element of $\Delta$, whose action was
already divided out on the total space of the bundle. Consequently the
normalizer quotient acts on the descended bundle and respects the
identification of its cube with the canonical bundle. Proper analytic
GAGA algebraizes the bundle and the finitely many descent isomorphisms
on the cover. Finite \et\ descent then gives the required root on
$X_{\CC_p}$. The covering degree may be divisible by three. Vanishing follows
by pullback and Lemma~\ref{polelemma}.
\end{proof}

\subsection{An arithmetic criterion}
Use the notation of the classification \cite[\S\S1--2, 5, 9]{py}.
Let $F$ be totally real, $E/F$ a CM extension, and $D$ a central
division algebra of degree three over $E$ with an involution of the
second kind. Write $J$ for its unitary similitude group, $U$ for
the special unitary group and $\mathbf{PU}=J/Z(J)$. There is one noncompact
real place of signature $(2,1)$. The distinguished finite place $v$
splits in $E$. Choose $w$ above $v$ of invariant $1/3$ and write
$k=F_v=E_w$. The only ramified places of $D$ are $w,\bar w$.
In this section and the next, $k$ and hence $E$ contain no primitive
cube root of unity.

Let $\bar P_u$ be the prescribed compact stabilizers at the finite
places, with $\bar P_v=\mathbf{PU}(F_v)$, and let $P_u$ be their inverse
images in $U(F_u)$. Set
\[
 \Gamma=\mathbf{PU}(F)\cap\prod_{u<\infty}\bar P_u,\qquad
 \Lambda=\operatorname{im}\left(U(F)\cap\prod_{u<\infty}P_u\to \mathbf{PU}(F)\right).
\]
The group $\Gamma$ is the projective lattice denoted by $\bar\Gamma$
in \cite{py}. In the classes used in the next section
$[\Gamma:\Lambda]=3$ by \cite[\S\S5.4, 5.9--5.13, 9.2, 9.8--9.9]{py},
after taking account of the order-three real center.

\subsection{The normal cover}
Let $\Pi\subset\Gamma$ be torsion-free of finite index. We assume
$[\Gamma:\Lambda]<\infty$. For each $u\ne v$ choose an open normal
subgroup $B_u\triangleleft\bar P_u$, equal to $\bar P_u$ almost
everywhere. The criterion we will use is the inclusion
\begin{equation}\label{level}
         \Lambda\cap\bigcap_{u\ne v}\operatorname{pr}_u^{-1}(B_u)
                         \subset\Pi ,
\end{equation}
where $\operatorname{pr}_u$ denotes localization. This condition
allows us to shrink any of the $B_u$.
Choose the compact open level $\mathbb S$ in the finite adelic points of $J$
as follows. At $v$ use $\OO_{D_w}^{\times}\times\OO_k^\times$
in $D_w^\times\times k^\times$, with the second coordinate the
similitude factor. At other places impose projection into $B_u$ and
unit reduced norm. These are compact open conditions since projection
together with reduced norm has finite kernel and is finite onto its
closed algebraic image. In using this level we require only that the
projection land in $B_u$, without any surjectivity assertion.
At one auxiliary place away from $v$ shrink $B_u$ to a sufficiently
deep normal congruence subgroup with torsion-free projective image.

\begin{lemma}\label{normalcover}
The connected component with adelic coordinate one in the complex
Shimura variety of level $\mathbb S$ has lattice equal to the left side
of \eqref{level}, with the auxiliary subgroup shrunk as above. Under
\eqref{level} it gives a finite \et\ Galois cover of
$\Pi\backslash\BB^2$.
\end{lemma}
\begin{proof}
The lattice is the projective image of $J(F)^+\cap\mathbb S$, where
the superscript refers to the chosen symmetric domain
\cite[Remark 2.1.9]{var}. For $g$ in this intersection,
$\lambda=\norm(g)$ is a global
unit and $\lambda\bar\lambda=\nu^3$ for the similitude $\nu$.
The unit $\lambda/\bar\lambda$ has absolute value one at every
archimedean embedding, hence is a root of unity of order prime to three.
Thus $\lambda^2=(\lambda/\bar\lambda)\nu^3$ is a cube, giving
$\lambda=c^3$ in $E$. Since $\nu=c\bar c$, we have $c^{-1}g\in U(F)$
with the required projective levels. Conversely a representative in $U(F)$ of an element of this intersection
has reduced norm one at every place. At $v$ it therefore lies in the
unit group of the division algebra, and the other level conditions are
automatic. This proves equality. The projective image of $U(F)$ is
normal in $\mathbf{PU}(F)$, by the central isogeny and the connecting map to the
first cohomology of its center. Intersecting with the normal local
conditions gives a normal subgroup of $\Gamma$. It has finite index
since $[\Gamma:\Lambda]<\infty$ and only finitely many open conditions
have been added to compact groups. By \eqref{level} we obtain a
finite \et\ Galois cover of the specified surface.
\end{proof}

\subsection{Uniformization and geometric components}
Identify $\CC$ abstractly with $\CC_p$ compatibly with the embedding of
$E$ determined by $w$, replacing the plane by its complex conjugate
if needed. Such an isomorphism exists because both algebraically
closed fields have transcendence degree the cardinality of the
continuum over $E$. For the embedding of $k$ into $\CC$ use the
inverse identification.

\begin{lemma}\label{uniformization}
On the uniformizing side, each fixed coset away from the local
division algebra factor gives the space
$\Omega_k\mathbin{\widehat\otimes}_k\widehat{k^{\rm nr}}$ modulo its arithmetic
stabilizer $A\subset\GL_3(k)$. Here $\Omega_k$ is the Drinfeld upper
half-space over $k$, and $\widehat{k^{\rm nr}}$ is the completion of
the maximal unramified extension of $k$. The action on the second
factor is by Frobenius to the power $v_k(\det g)$ for $g\in A$.
If $Z=A\cap k^\times$, then $v_k(\det Z)=m\ZZ$ for some $m>0$.
\end{lemma}
\begin{proof}
Varshavsky's uniformization theorem
\cite[Main Theorem (a), \S2.2.2, Corollary 3.2.2]{var},
\cite[\S\S2.7--2.13]{var2} applies in degree three with one indefinite
place. The group on the uniformizing side is definite at infinity,
split at $v$, and unchanged at the other finite places. Here one can
take the matrix algebra over $E$ with conjugate transpose. At a
nonsplit finite place a three-dimensional hermitian form is unique
up to similarity by the dimension and determinant classification,
since scaling changes the determinant norm class by the cube of a scalar.

The full level $\OO_{D_w}^{\times}$ at the division algebra factor
gives $\Omega_k$ over $\widehat{k^{\rm nr}}$ with the indicated
Frobenius action \cite[\S1.4.1(b), proof of Proposition 1.5.2]{var}.
Fixing a coset in the remaining factors, including the similitude
coordinate at $v$, leaves the quotient by $A$.

To see that the valuation subgroup of $Z$ is nonzero, make a
positive power of the fractional ideal $(w/\bar w)$ principal.
A further power of a generator satisfies the compact open conditions
away from $v$, since it is a unit at each such place and only finitely
many conditions are nontrivial on units. Its similitude at $v$ is a
unit and its $w$-valuation is nonzero.
\end{proof}

\begin{lemma}\label{geometric}
For $A,Z,m$ as in Lemma~\ref{uniformization}, every geometric
component of the corresponding quotient over $\CC_p$ is of the form
$\Delta\backslash\Omega$, where
\[
 \Delta=\ker\bigl(A/Z\xrightarrow{v_k(\det)\bmod m}\ZZ/m\bigr)
                  \subset\PGL_3(k)
\]
is a torsion-free cocompact lattice.
\end{lemma}
\begin{proof}
The scalars act trivially on $\Omega_k$ and on the coefficient field
through the subgroup generated by the $m$-th power of Frobenius. The
resulting field of descent is the unramified extension of degree $m$
\cite[proof of Proposition 1.5.2]{var}. Its $m$ embeddings into
$\CC_p$ give copies of $\Omega$, permuted by $A/Z$ by determinant
valuation modulo $m$. Each orbit gives the quotient of a single copy
by its stabilizer $\Delta$.
The group $A/Z$ is discrete cocompact by \cite[\S\S1.1, 1.5]{var},
so the same holds for its finite-index subgroup $\Delta$.
The auxiliary level makes its projective action torsion-free, since a
rational point of the adjoint group embeds at each place and the
auxiliary local subgroup is torsion-free, also after conjugation.
\end{proof}

\begin{proposition}\label{zero}
Under \eqref{level} the ball quotient $\Pi\backslash\BB^2$ has a
cubic root $L$ of its canonical bundle with $h^0(2L)=0$.
\end{proposition}
\begin{proof}
The connected normal cover of Lemma~\ref{normalcover} remains
connected after transport to $\CC_p$. Its analytification is one of
the geometric components of Lemma~\ref{geometric}. Apply
Proposition~\ref{descent} and transport the root and vanishing back
along the field isomorphism.
\end{proof}

\section{Thirty-four pairs from arithmetic subgroups}\label{arithmetic}
We verify \eqref{level}. We follow the labels $a$ for
$(F,E)=(\QQ,\QQ(\sqrt{-a}))$ and $\mathcal C_{10},\mathcal C_{20}$ of \cite{py}.
The set $T_1$ denotes the additional local choices in
\cite[\S1, Tables 1--2]{cs}. The required completions are displayed below.
For the last two rows the extensions of $\QQ_2$ are totally ramified.
All the indicated fields satisfy the hypothesis on cube roots of unity.

\subsection{Principal subgroups}\label{principal}
Put $N=[\Gamma:\Pi]$. The two right columns give the cases
$\Pi=\Gamma$ and $\Pi=\Lambda$, respectively. In the last column the
number of each pair is followed by $|H_1(X,\ZZ)|$ in parentheses.
The orders follow from \cite[Table~3]{ly} with the numbering of
\cite[Tables~2--10]{st}.
\begin{center}
\begin{tabular}{@{}llll@{}}\toprule
Class&$k$&$N=1$&$N=3$, pair and homology order\\\midrule
$a=1$&$\QQ_5$&3&$1\ (248),\quad 2\ (124)$\\
$a=2$&$\QQ_3$&6&$4\ (52),\quad 5\ (52)$\\
$a=7$&$\QQ_2$&18, 19&$14\ (56),\quad 16\ (28)$\\
$a=15$&$\QQ_2$& &$20\ (28),\quad 25\ (14)$\\
$a=23$&$\QQ_2$&30, 31&\\
$\mathcal C_{10}$&$\QQ_2(\sqrt2)$&&$39\ (14),\quad 40\ (7)$\\
$\mathcal C_{20}$&$\QQ_2(\sqrt7)$&&$47\ (28),\quad 49\ (28)$\\\bottomrule
\end{tabular}
\end{center}
In all twelve index-three cases, $3$ is prime to the order of the
abelianization of $\Pi$. Thus $\Pi$ has trivial image in
$\Gamma/\Lambda\simeq\ZZ/3$, and equality with $\Lambda$ follows by
index. All eighteen pairs satisfy \eqref{level} with no additional
conditions, so Proposition~\ref{zero} applies.

\subsection{Reduction on the local lattices}\label{local}
We recall explicitly the maps used below. At a nonsplit place $u$ of
odd residue characteristic use a hyperbolic pair $e,f$ and an
orthogonal unit vector $b$, allowing scalar rescaling of the hermitian
form $h_u$. A projective unitary similitude has an ordinary unitary
representative, since the cube of the similitude is a norm and the
norm quotient has exponent two. Such a representative stabilizing the
lattice class preserves the lattice itself.

At a ramified place the reduction of a self-dual lattice is a
nondegenerate ternary symmetric space. Its projective orthogonal group
is $\mathrm{SO}_3(\FF_q)\simeq\PGL_2(\FF_q)$. The special unitary
stabilizer surjects onto it. An integral orthogonal basis gives
a unimodular symmetric matrix over the base ring, and integral special
orthogonal matrices lift by smoothness. For a vertex of the second
type take the lattice $M$ on the basis $\pi^{-1}e,f,b$ with local
uniformizer $\pi$ in the extension. Its dual $M^\#$ has basis
$e,\pi f,b$, and $\pi h_u$ induces a nondegenerate form on $M/M^\#$.
In the unramified case take $\pi$ in the base field. The form is
hermitian and the projective image is $\mathrm{PU}_2(\FF_q)\simeq
\PGL_2(\FF_q)$. Lift a full unitary matrix on the plane and compensate
its determinant on $b$. In the ramified case take $\bar\pi=-\pi$.
The two-dimensional block is alternating after multiplication by
$\pi$, so $\SLg_2$ over the base ring acts directly on the first two
coordinates. The image is $\mathrm{PSL}_2(\FF_q)$. In all cases strong
approximation for $U$, noncompact at an archimedean place, realizes
the full indicated image on $\Lambda$.

\subsection{A second character at three}\label{second}
Consider $a=15$ with $T_1=\{3\}$ or $\{3,5\}$, giving respectively
22--24 and 27--29. Here $\Lambda$ is torsion-free of index three
and itself gives a plane \cite[\S\S5.9--5.13]{py}. The six groups,
all of index three in the corresponding $\Gamma$, have no $S_3$
quotient \cite[Fact 4.2, Table 5]{st}. In particular this holds for
$\Lambda$ itself. A nonnormal subgroup of index
three in $\Gamma$ would give an $S_3$ quotient whose restriction to
$\Lambda$ is still surjective, since $S_3$ has no nontrivial quotient
of order dividing three. Hence the subgroups are normal.

The abelianization of the group of 22 or 27 is $\ZZ/42$ or $\ZZ/21$,
respectively, by \cite[Table~1]{st}. Restriction of additive
characters to either of these normal subgroups has kernel of dimension
one, coming from the index-three quotient. The image has dimension
at most one by the abelianization. Thus
$\dim_{\FF_3}\Hom(\Gamma,\FF_3)\le2$. One character has kernel
$\Lambda$. Another is given by the second type of vertex at the
ramified place $3$ with $\pi=\sqrt{-15}$, via
\[
    \bar P_3\longrightarrow\mathrm{PSL}_2(\FF_3)=A_4
             \longrightarrow A_4/V_4=\ZZ/3 ,
\]
where $V_4$ is the normal Klein four group. This character is
surjective on $\Lambda$ by \S\ref{local}. The intersection of its
kernel with $\Lambda$ lies in all the subgroups in question.
This gives \eqref{level} without changing the level at $v=2$.

\subsection{Nonnormal subgroups at three}\label{atthree}
For $a=7$ with $T_1=\{3\},\{3,7\}$, $a=15$ with
$T_1=\varnothing,\{5\}$ and $\mathcal C_{20}$ with $T_1=\{3^+\},\{3^-\}$,
there are two pairs in each class. One is principal by
\S\ref{principal}. At the indicated place over three the completion
of $F$ is $\QQ_3$. In the $a=15$ case use the ramified self-dual
vertex, in the other cases the unramified second type. By
\S\ref{local} the projective reduction $\rho$ has image
$\PGL_2(\FF_3)=S_4$ already on $\Lambda$.

We check that elements of order three retain this order. Lift such
an element to $g\in J(F)$ by Hilbert 90 for the center
$\operatorname{Res}_{E/F}\mathbb G_m$. Then $g^3=\lambda\in E^\times$.
A noncentral element of the cubic division algebra generates a cubic
field. Thus its minimum polynomial is $X^3-\lambda$ and
$\norm(g)=\lambda$ is not a cube. Its norm to $F$ is a cube. Away from
$v$ all valuations are divisible by three, by preservation of lattice
classes at split places and the norm equation at nonsplit places.
Representatives modulo cubes are
\[
 \begin{array}{c|c|c}
 E&\lambda&\text{valuations over }v\text{ up to order}\\\hline
 \QQ(\sqrt{-7})&1\pm\sqrt{-7}&1,2\\
 \QQ(\sqrt{-15})&(1\pm\sqrt{-15})/4&-1,1\\
 \QQ(\sqrt7,\sqrt{-1})&1\pm\sqrt{-7}&2,4
 \end{array}
\]
The two valuations above $v$ add to zero modulo three. The
three class groups have no $3$-torsion. The absolute discriminants
$7,15,784$ give Minkowski bounds below $2,3,5$, respectively.
In the last two fields the primes over two have squares generated by
$(1\pm\sqrt{-15})/2$ and $(1\pm\sqrt{-7})/2$, respectively, and in
the last field the primes over three have norm nine. Thus an element
with all valuations divisible by three and norm a cube is a cube by
the unit argument in Lemma~\ref{normalcover}. This proves completeness
of the list.

Scale $g$ accordingly. At the place above three it preserves the
lattice because $\lambda$ is a unit. In the ramified case
$\lambda-1$ has valuation one. In the other cases, for $r^2=-7$,
$(1+r)^8\equiv1+3r\pmod9$, so $\lambda^9-\lambda$ has valuation one.
Consequently $(X+c)^3-\lambda$ is Eisenstein for $c=1$ or $c=\lambda^3$,
respectively. Every stable lattice is a fractional ideal of the ring
of integers generated by $g-c$. Reduction of $g$ gives one Jordan
block of length three, and on a stable two-dimensional quotient one
of length two. The reduction of the fractional ideal, after
choosing a generator, is the truncated polynomial ring
$\kappa[z]/(z^3)$ over the residue field $\kappa$, with $g-c$ acting
by multiplication by $z$. There is a unique one-dimensional stable
subspace $(z^2)$. Rescaling the lift by a local unit to obtain an
ordinary unitary representative does not change the projective
order, which is three as asserted.

The inverse image of a Sylow $2$-subgroup of $S_4$ is nonnormal of
index three, self-normalizing and torsion-free, since $\Lambda$ is
torsion-free of index three. It satisfies \eqref{level} with the
local reduction kernel. Its covolume equals that of a fake projective
plane, and its first Betti number vanishes by Rogawski's vanishing
theorem for the congruence subgroup it contains, followed by transfer
\cite[\S5.9]{py}. Thus the quotient is a fake projective plane.
In these classes the maximal arithmetic group containing a plane
group is unique \cite[\S1]{cs}, so its automorphisms are the normalizer
quotient in $\Gamma$. This distinguishes the new plane from the
principal one and gives 15, 17, 21, 26, 48 and 50.

\subsection{Reduction at seven}\label{atseven}
Let $a=7$, $v=2$, and $T_1=\varnothing$ or $\{7\}$. Here $N=21$ and
the only nontrivial torsion in $\Lambda$ has order seven
\cite[\S\S5.6, 5.9]{py}. The two reduction images at seven are
$\PGL_2(\FF_7)$ and $\mathrm{PSL}_2(\FF_7)$ of respective orders
$336,168$, by \S\ref{local}. The latter uses $\pi=\sqrt{-7}$.
Any element of order seven is in $\Lambda$ and lifts to order seven
in $U(F)$ since the rational center is trivial. A nontrivial eigenvalue
$\zeta_7$ is a primitive seventh root of unity and generates the totally ramified cubic extension of
$\QQ_7(\sqrt{-7})$ with uniformizer $\zeta_7-1$. The fractional ideal
argument again gives a single Jordan block and detects order seven.
Any lift of a projective element of order three has trace zero by the
minimum polynomial argument. Trivial projective reduction would give
three eigenvalues in $\{1,-1\}$, since the ternary orthogonal or binary
symplectic scalar is a sign and the residual determinant is a sign.
Their sum cannot vanish modulo seven.

In either group take the inverse image of a Sylow $2$-subgroup.
It has index $21$. Any nontrivial finite order element would have
a power of prime order, necessarily three or seven by the index of
$\Lambda$ and the torsion calculation in $\Lambda$. The two order
tests exclude both, so the subgroup is torsion-free. The
same covolume and vanishing argument as above applies, and
\eqref{level} holds. These Sylow subgroups are self-normalizing.
In $\mathrm{PSL}_2(\FF_7)\simeq\GL_3(\FF_2)$ they fix a
unique complete flag and are its stabilizer. In $\PGL_2(\FF_7)$ the normalizer of a Sylow $2$-subgroup normalizes
its intersection with the index-two subgroup $\mathrm{PSL}_2(\FF_7)$.
Its order is therefore at most $2\cdot 8=16$, the Sylow order itself. Thus we obtain
8 and 13, with trivial automorphism group.

For $T_1=\{7\}$ take also the stabilizers $H_1,H_2$ of a point and a
plane of $\FF_2^3$. They have order $24$ and are nonconjugate since
a simultaneous stabilizer has order $8$ or $6$. The subgroups
$\Lambda\cap\rho^{-1}(H_i)$ have index $21$ in $\Gamma$, contain
no torsion by the order-seven test and satisfy \eqref{level}.
They map onto $H_i$, so are not conjugate in $\Gamma$.
Their normalizers are $\rho^{-1}(H_i)$ since the $H_i$ are
self-normalizing, giving automorphism group of order three.
Together with the order-$21$ and trivial automorphism examples
this accounts for four distinct $\Gamma$-classes. There are precisely
four such classes \cite[pp.~8--9]{cart} and four conjugate pairs
\cite[Table 1]{cs}, so these last two give 11 and 12 in some order.
Both counts are needed, because two subgroups that are nonconjugate
in the finite group could still give ball quotients that are
isomorphic or complex conjugate.

By Proposition~\ref{zero}, all thirty-four pairs in
\S\ref{arithmetic} therefore admit a cubic root with acyclic square.

\section{Linear systems on common covers}\label{covers}
\subsection{A dihedral action}\label{dihedral}
For plane 9, write $X$ for this plane and $X_7$ for plane 7. By
\cite[Propositions 2.1--2.2, Corollary 2.3]{bjl} they have a common
finite \et\ cover $Z$ with action of
\[
 ((\langle t_1,t_2\rangle)\times\langle t_3\rangle)
             \rtimes\langle t_4\rangle=(\mathrm{Dih}_7\times \ZZ/7)\rtimes \ZZ/3 .
\]
Here $\mathrm{Dih}_7$ is dihedral of order fourteen. The involution $t_1$
inverts $t_2$ of order seven, and $t_4$
fixes $t_1$ and conjugates $t_2,t_3$ to $t_2^4,t_3^2$. The quotients
by $\langle t_1,t_3\rangle$ and $\langle t_1,t_2\rangle$ are $X$ and
$X_7$, respectively. Put $T=Z/\langle t_3\rangle$.

The root $3L_7=K_{X_7}$ is unique since $H_1(X_7,\ZZ)=(\ZZ/2)^4$.
It has a unique linearization for $t_3$ compatible with cubing, since
cubing is invertible on the order-seven character group. Rescale a
lift of $t_4$ to order three. It preserves the preceding compatibility
by conjugation, even if on $3L_7$ it differs from the canonical action
by a scalar. Uniqueness gives the semidirect product relation.
The pullback to $Z$ is therefore linearized under the whole group,
compatibly with cubing on $\langle t_1,t_2,t_3\rangle$. Descend first
to $T$ and then to $X$, obtaining roots $A$ and $L$.

A nontrivial $t_2$-weight in $H^0(T,2A)$ would force all six nonzero
weights to occur since $-1$ and $4$ generate $\FF_7^\times$.
But $A^2=2$ and $h^0(T,4A)=6$, whereas the products would span at
least eleven dimensions. Thus $t_2$ acts trivially. Any section of
$2L$ pulled to $Z$ is fixed by $t_1,t_2$ and descends to a section
of $2L_7$, which vanishes by \cite[Theorem 0.1]{keum}.

\subsection{Nine automorphisms}\label{nineaut}
For 32, 38 and 41 the automorphism group $B=(\ZZ/3)^2$ preserves the
unique root $3L=K_{X^{\prime}}$ on the plane $X^{\prime}$. Every nontrivial element
has three fixed points with tangent eigenvalues $\zeta,\zeta^{-1}$,
where $\zeta$ is a primitive cube root \cite[Theorem 5]{ly}.
There is no common fixed point, since otherwise the faithful tangent
representation would embed $B$ in a one-dimensional torus. Hence
independent generators $a,b$ act so that $a$ cyclically permutes
the fixed points of $b$.

Choose lifts to $L$ of order three. If they commuted, $b$ would have
the same scalar on the three fixed fibers. Rescaling would give
trivial stabilizer actions, hence descent to a Cartier bundle on
$X^{\prime}/\langle b\rangle$, impossible since $L^2=1$. The commutator is
a nontrivial cube root $\xi$. Taking determinants on $H^0(X^{\prime},2L)$
shows its dimension is divisible by three. Since $h^0(X^{\prime},4L)=3$
by Kodaira vanishing and Riemann--Roch, the product estimate forces
$h^0(X^{\prime},2L)=0$.

Moreover $|4L|$ maps dominantly to $\PP^2$. The projective action
on sections is faithful by the nontrivial commutator for every
pair of independent generators. An image curve is excluded by the
same rationality argument as in \S\ref{nine}.

\subsection{Nonnormal triple covers}\label{triple}
For 33--35 take the maximal arithmetic group $\Gamma$ of class
$\mathcal C_2$, $p=2$, $T_1=\varnothing$. Let $N$ be the group of $X^{\prime}$, plane
32, and $\Pi$ that of the chosen plane $X$. By
\cite[Table 2]{cs}, \cite[\S7.1.3, Table 7]{st}, \cite[Table 1]{ly}
we have
\[
 N\triangleleft\Gamma,\quad B=\Gamma/N=(\ZZ/3)^2,\quad
 [\Gamma:\Pi]=9,\quad [N_\Gamma(\Pi):\Pi]=3 .
\]
The abelianization of $N$ is $\ZZ/2\times \ZZ/7$, while that of $\Pi$ has
$3$-part $\ZZ/9$. Thus the image of $\Pi$ in $B$ has order three.
For $\Delta=N\cap\Pi$ both indices are three. The subgroup $\Delta$
is normal in $\Pi$ and nonnormal in $N$, which has no quotient of
order three. In particular $N_N(\Delta)=\Delta$.
We have finite \et\ maps
\[
                 X^{\prime}\xleftarrow{p}Y=\Delta\backslash\BB^2
                             \xrightarrow{f}X.
\]
The normalizer $N_\Gamma(\Pi)$ normalizes $\Delta$ and maps modulo
$\Delta$ injectively to $B$ by the preceding normalizer equality.
Both groups have order nine. Hence $B$ acts on $Y$, $p$ is equivariant
and $f$ is the quotient by a subgroup of order three.

Let $\mathcal V$ be the rank-two bundle on $X^{\prime}$ associated with the standard
representation of the $S_3$-monodromy of $p$. Then
$p_*\OO_Y=\OO_{X^{\prime}}\oplus \mathcal V$. By \S\ref{nineaut},
\[
                H^0(Y,2p^*L)=H^0(X^{\prime},L^{\otimes2}\otimes \mathcal V).
\]
Its dimension is divisible by three by pulling back the commutator.
The invariant symmetric form on $\mathcal V$ gives every nonzero section a
nonzero norm in $H^0(X^{\prime},4L)$. Otherwise on the connected Galois closure
its values lie in the union of the two isotropic lines, hence in one
of them by irreducibility. The two are exchanged by $S_3$.

If the space is nonzero, choose a three-dimensional subspace $U$.
The dual of the induced pairing $\Sym^2 U\to H^0(X^{\prime},4L)$ is a
base-point-free system of conics on $\PP(U)$, by nonvanishing of the
norm. By Bertini a general member has rank three. But evaluation at
any point of $X^{\prime}$ gives rank at most two since the pairing factors
through a rank-two fiber. These projective evaluations are dense by
dominance of $|4L|$, a contradiction.

For the cyclic group of $f$ an order-three lift on $L$ is automatically
compatible with cubing. The difference character on $3L$ is trivial
at a fixed point, since the tangent determinant is one. Pull this
linearization to $Y$ and descend along $f$. This gives the desired
root on $X$, with vanishing by pullback.

\section{The four pairs without a cubic root}\label{c18}
We now work simultaneously with 42--45. We describe the groups,
the bundles on the common cover, and the restrictions on their
characters before choosing the three summands of $K_X$.

\subsection{The covers}
In class $\mathcal C_{18}$ with $p=3$ use the groups
$\Gamma=\bar\Gamma_P,\Pi=\bar\Gamma_I,\Lambda=\bar\Lambda_P$
of \cite[\S\S9.6--9.7]{py}. The subscripts indicate a vertex
and an incident Iwahori edge at two. Here
\[
   [\Gamma:\Pi]=3,\qquad B=\Gamma/\Lambda=(\ZZ/3)^2,\qquad
   X=\Pi\backslash\BB^2,\qquad Y=\Lambda\backslash\BB^2 .
\]
The plane $X$ is 45. Three of the four order-three subgroups of $B$
act freely on $Y$, with quotients $p_i:Y\to X_i$ for $i=42,43,44$.
Write $B_i$ for the corresponding subgroups and $T$ for the fourth.
These identifications are those of \cite[\S7.2, Figures 4--5]{st},
with compatible complex structures. Plane 45 has trivial automorphism
group \cite[Remark 1.6]{keum}, so $\Pi$ is nonnormal and the
three-coset image is $S_3$. As $S_3$ and $B$ have no common
nontrivial quotient the combined map to $S_3\times B$ is surjective.
Let $\widetilde X$ be the ball quotient of its kernel. For a subgroup $J$ of
order two in $S_3$,
\[
           \widetilde X/S_3=Y,\qquad \widetilde X/(J\times B)=X .
\]
Both covers are \et\ since $\Lambda,\Pi$ are torsion-free.
In particular $B$ acts freely on $\widetilde X$. Compare the other common
cover of 45 in \cite{bw}.

The group $B/B_i$ acts on $X_i$ as its full automorphism group.
Its three fixed points have tangent weights $\zeta,\zeta^{-1}$
\cite[Theorem 5 and Table 3]{ly}. Their preimages are the nine fixed
points of $T$, in three $B$-orbits. The invariant torsion subgroup
of each $\Pic X_i$ is $\ZZ/2\oplus \ZZ/3$. These are the full
$2$- and $3$-parts, with trivial order-three action. Only 42 has
additional torsion, of order thirteen. An invariant bundle of order
thirteen would linearize with trivial thirteenth power. Stabilizers
would then act trivially on the fixed fibers, giving descent to the
quotient. This contradicts the order six of the first homology of
the quotient in \cite[Table 3]{ly}, by the Kummer sequence.

\subsection{A root on the common cover}
An invariant bundle of degree one exists on each $X_i$. The
minimal resolution $Z$ of $X_i/(B/B_i)$ is crepant with three
$A_2$ configurations, $p_g=q=0$ and $K_Z^2=3$. Its canonical class
is primitive in the unimodular free intersection lattice, so there
is a divisor $D$ with $K_ZD=1$. Push down and pull back on the smooth
locus, then take closure. The resulting invariant divisor on $X_i$
meets $K_{X_i}$ in three. Change it by invariant $2$-torsion to
obtain a bundle $L_i$ such that $K_{X_i}-3L_i$ has exact order three.
This uses nondivisibility of $K_{X_i}$.

The cover $p_i$ kills this order-three group, so $M=p_i^*L_i$
satisfies $3M=K_Y$, $M^2=3$. This root is unique. If $\Pic(Y)[3]$
were nonzero, $B_i$ would fix a nonzero element in
$\Hom(\pi_1 Y,\FF_3)$ by unipotence in characteristic three. Its
kernel would be normal in $\pi_1 X_i$ with quotient of order nine,
hence abelian, contradicting the order-three primary part of
$H_1(X_i,\ZZ)$. Give $M$ a $B$-linearization by pulling back a cyclic
linearization of one $L_i$. We may take all $L_i$ to be its descents.

Let $\ve$ and $\mathcal V$ be the sign line bundle and standard rank-two
bundle of the $S_3$-cover $\widetilde X\to Y$, with their natural
$B$-linearizations. Thus $2\ve=0$, $\det \mathcal V=\ve$, and $\ve$ descends
to the nonzero order-two bundle $\tau_i$ on each $X_i$. Put
\[
 \widehat B\simeq\FF_3^2,\qquad
 \delta=\text{character of the linearized trivial bundle }K_Y-3M .
\]
Changing the linearization of $M$ by a character of $B$ changes
the character of $3M$ by three times that character, hence by zero.
If $\delta$ were trivial on $B_i$, the isomorphism $3M\simeq K_Y$
would descend to $3L_i\simeq K_{X_i}$, contradicting nondivisibility.
At a fixed point of $T$ both the canonical fiber and the cube of any
linearized fiber have trivial character, the former by the two tangent
weights. Consequently $\ker\delta=T$.

\begin{lemma}\label{weights}
For $s=0,1$, $T$ acts trivially on $H^0(Y,3M+s\ve)$, and every
character of $B$ occurs exactly once in $H^0(Y,4M+s\ve)$.
\end{lemma}
\begin{proof}
The fiber characters of $M$ at the three orbits of $T$-fixed points
are distinct. On $X_i$ the holomorphic Lefschetz formula implies
that $(u_1+u_2+u_3)/3$ is an algebraic integer for the three fiber
scalars of a generator on $L_i$. If exactly two agree its norm is
$1/3$. If all agree, rescale to descend the bundle to the quotient,
impossible since $L_i^2=1$. This proves distinctness. The fiber of
$\ve$ at every fixed point has trivial $T$-action since its square
is equivariantly trivial.

Both $Y$ and the sign double cover $\widetilde X/A_3$ are abelian \et\ covers
of $X_i$, so have irregularity zero. For $3M+s\ve$ we obtain
$h^1=0$, $h^2=1-s$ and $h^0=2+s$. The Lefschetz number for a
generator of $T$ is $9/3=3$. The trace on $H^2$ is $1-s$ by
duality and $\delta|_T=0$. Hence the trace on $H^0$ equals its
dimension. For $4M+s\ve$ higher cohomology vanishes and $h^0=9$.
The trace vanishes outside $T$ by freeness and on $T\setminus\{1\}$
by the distinct characters just computed. This is the regular
character.
\end{proof}

\subsection{Scalar sections}
For $s=0,1$ write $D_s\subset \widehat B$ for the weights occurring in
$H^0(Y,2M+s\ve)$. We use restrictions of these sets to the $B_i$.
We write $B_i^\perp\subset \widehat B$ for the characters trivial on $B_i$.
\begin{lemma}\label{sidon}
Let $\mathcal S=(D_0\times\{0\})\cup(D_1\times\{1\})$ in
$\widehat B\oplus\ZZ/2$.
\begin{enumerate}
\item[\textup{(a)}] The unordered pair sums in $\mathcal S$ are distinct,
including sums of a point with itself.
\item[\textup{(b)}] We have $|D_0|+|D_1|\le4$ and $|D_s|\le3$ for both signs.
Three points in one $D_s$ are noncollinear.
\item[\textup{(c)}] At least one of the sets $D_0,D_1$ has size at most one.
\item[\textup{(d)}] If $H^0(Y,M+s\ve)\ne0$ for some $s$, then
$|D_0|+|D_1|\le2$.
\end{enumerate}
\end{lemma}
\begin{proof}
First, on $X_{43}$ there is at most one invariant effective divisor
of degree one. Each such divisor pulls back to the divisor of an
eigensection of $M$ or $M+\ve$, since the only torsion on $X_{43}$
has orders dividing six. For two such sections $u,v$ the $T$-weight
of $u^2v$ is zero by Lemma~\ref{weights}, so $u,v$ have the same
$T$-weight. They vanish simultaneously on at least two of the three
fixed orbits by the distinct fiber characters. Two different
degree-one curves downstairs would then meet in two points, whereas
their intersection number is one.

Choose a nonzero eigensection at each weight in each $D_s$. Their
divisors descend to distinct invariant degree-two divisors on $X_{43}$.
Each is irreducible and reduced or twice the unique invariant
degree-one curve, since a cyclic group of order three cannot permute
two components nontrivially. The divisor of a product thus determines
the unordered pair of factors. Equal sums of weights and signs would
give proportional products by Lemma~\ref{weights}. This proves (a).

All ordered nonzero differences are therefore distinct, so
$|\mathcal S|(|\mathcal S|-1)\le17$, and the analogous bound for
one sign has right side eight. Three points of one sign cannot be
collinear, as the sum of two would be twice the third. This gives (b).

The two signs
cannot have a common weight, by squaring. If each sign contains a
pair, the two lines determined by the pairs cannot be parallel
because their differences would coincide up to order. At the
intersection $p$ the sum $2p$ is realizable using either pair,
since $p$ is one endpoint or the midpoint. This contradicts (a), proving (c).

For (d), a degree-one eigensection forces all weights in $D_0\cup D_1$
to have the same restriction to $T$ by multiplying and applying
Lemma~\ref{weights}. Three points on this line include two of one
sign whose sum is twice the third, again impossible.
\end{proof}

\section{The three free quotients}\label{free}
We finish the proof for 42--44. Two observations control separately
the degree-one and degree-two exclusions in \eqref{good}.

\begin{lemma}\label{one}
On each $X_i$, if an invariant effective divisor $C$ of degree one
exists, it is unique and the only invariant effective divisor of
degree two is $2C$.
\end{lemma}
\begin{proof}
An invariant divisor of degree one pulls up to a $B$-invariant divisor
on $Y$ and descends to every other free quotient. Uniqueness follows
from the argument on $X_{43}$ in the proof of Lemma~\ref{sidon}(a).
The curve $C$ is smooth of genus three by \cite[Lemma 8]{ly}.
It has precisely two fixed points $b,c$ and elliptic quotient by
Riemann--Hurwitz. In particular $K_C\sim2(b+c)$.

For any nonzero invariant torsion bundle $R$ choose a linearization
trivial at all fixed fibers. For the order-two part take a trivial
square linearization and for the order-three part use the deck
characters of $p_i$, since $T$ is complementary to $B_i$.
By \eqref{twisted} and the Lefschetz formula the unique section
of $K_{X_i}+R$ has trace $3/3=1$. If its divisor passes through
a fixed point the multiplicity is at least two, since the cotangent
action has no invariant linear term.

Suppose $D\ne2C$ is invariant of degree two. It cannot contain $C$.
The divisor $C+D$ is a torsion twist of $K_{X_i}$, necessarily
nontrivial as $p_g=0$. Thus $D|_C=b+c$. Write $D=2C+t$ for a
torsion class $t$. By adjunction and $2D|_C\sim K_C$,
$2t=K_{X_i}-3C$ after restriction to $C$ and hence on $X_i$.
Indeed restriction is injective on torsion by
$H^0(R)=H^1(R-C)=0$ for $R\ne0$, using duality and Kodaira vanishing.
In particular $t\ne0$. Put $A=C+t$. Then $A+D=K_{X_i}$, $A+C=D$
and $h^0(A)=0$ by uniqueness, since an effective invariant line
bundle has an eigensection.

Set $r=h^0(D)>0$. Riemann--Roch and duality give
$h^1(A)=h^1(D)=r$. In the cohomology sequence of
$0\to A\xrightarrow{s_C}D\to D|_C\to0$, the map
$H^1(A)\to H^1(D)=H^1(A)^*$ is alternating by the sign in the
cup product of two classes of degree one. Consequently
$h^0(D|_C)=2r-\operatorname{rank}H^1(s_C)$ is positive and even.
Thus $b+c$ is a hyperelliptic pencil divisor. The order-three
automorphism induces an order-three automorphism on the base
$\PP^1$, as the kernel has order two. Its two fixed points must both
belong to the eight branch points by counting orbits modulo three.
Thus $b,c$ are distinct Weierstrass points and cannot form a fiber.
\end{proof}

\begin{lemma}\label{triangle}
Each $D_s$ restricts to at most two characters on each $B_i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{sidon}(b), only a noncollinear triple needs consideration. By
\cite[proof of Proposition 7.9]{st}, after compatible choices of
conjugates there is a field automorphism carrying $(Y,B_{43})$ to
$(Y,B_{44})$. It preserves $B$, since the normalizer of each
$B_i$ in $\Aut(Y)$ modulo $B_i$ embeds in $\Aut(X_i)$, and
$B$ already realizes this group. It preserves the unique nonfree
subgroup $T$ and the subgroup $B_{42}$ distinguished by the
order-thirteen quotient of the abelianization of the plane group.
On the character plane the action includes the action on roots of
unity. Its linear part fixes $\delta$ by uniqueness of $M$ and
independence of the lift. It preserves $B_{42}^\perp$ and exchanges
$B_{43}^\perp,B_{44}^\perp$. Thus it acts by $(1,-1)$ on
$T^\perp\oplus B_{42}^\perp$. The two sets $D_s$ are each preserved
up to translation by this linear map. Changing the linearization
of $M$ translates weights, while the invariant order-two bundle
is unique by descent to $X_{43}$ with square-trivial linearization.

An affine map with this linear part preserving a triangle must transpose
two vertices. It cannot fix all three and its cube has nonidentity
linear part. The transposed edge has direction $B_{42}^\perp$,
and the remaining directions are exchanged, so are $B_{43}^\perp$
and $B_{44}^\perp$. Each restriction identifies the endpoints of
one edge, proving the lemma.
\end{proof}

Consider the six bundles $L_i+s\tau_i+t$ where $s=0,1$ and $t$ runs
over the order-three subgroup, including zero. If an invariant
degree-one curve exists, Lemma~\ref{one} excludes at most two bundles
in total from \eqref{good}. Otherwise there are no first exclusions
and the second exclusions in each sign are exactly the number of
restrictions of $D_s$ to $B_i$, by descent. Lemma~\ref{triangle}
bounds the exclusions by two per sign, and Lemma~\ref{sidon}(c)
bounds the total by three. Thus there are either two good choices of
sign zero, or one of sign zero and two of sign one.

Two different character choices $u,v$ in a single sign supply the
three distinct sums $2u,u+v,2v$ in $\ZZ/3$. A third choice of sign
zero translates this full set by its character. Since the two equal
signs cancel, we can realize $K_{X_i}-3L_i$ as the sum of the three
twists. This gives the required bundles for pairs 42--44.

\section{The nonnormal subgroup}\label{last}
It remains to handle plane 45. Here we also have to take account of
the standard representation of $S_3$. Define
\[
     S=\{t\in \widehat B:H^0(Y,M^{\otimes2}\otimes \mathcal V)_t\ne0\},
\]
where a subscript denotes a character space. The next proposition bounds $S$.

\begin{proposition}\label{cap}
There are no three distinct collinear points of $S$. In particular
$|S|\le4$.
\end{proposition}
\begin{proof}
For each $t\in S$ choose a nonzero eigensection $s_t$. Write
\[
 q_{tu}=(s_t,s_u)\in H^0(Y,4M)_{t+u},\qquad
 d_{tu}=s_t\wedge s_u\in H^0(Y,4M+\ve)_{t+u}.
\]
Here the parentheses denote the invariant symmetric pairing on $\mathcal V$.
As in \S\ref{triple}, $q_{tt}\ne0$. We claim that $d_{tu}\ne0$ if
$t\ne u$. Otherwise the two sections lie in a $B$-invariant saturated
rank-one subsheaf of $M^{\otimes2}\otimes \mathcal V$. It is a line bundle
$2M+F$, since a saturated subsheaf of a vector bundle on a smooth
surface is reflexive. We have $F\cdot M<0$. The pullback of
$F$ to $\widetilde X$ injects into a trivial rank-two bundle, so its degree is
nonpositive. Equality would make a nonzero component of that injection
an isomorphism, giving an invariant constant line in the standard
representation of $S_3$.

Descend $2M+F$ to $X_i$ by $B_i$. The resulting bundle $A$ has
degree less than two since $M\cdot(2M+F)<6$. Its pullback has two
independent sections. Degree at most zero is impossible. For degree
one its pullback sections are the sum of the sections of $A+jR$
for $j=0,1,2$ and $R$ the character bundle of $p_i$. These three
bundles have the same cube, contradicting \eqref{twisted} and the
observation after it. This proves the claim.

Suppose now that $t_1,t_2,t_3$ are collinear. Set $q_i=q_{t_it_i}$.
They are independent by their distinct weights. For distinct $i,j,k$
we have $t_i+t_j=2t_k$, so Lemma~\ref{weights} gives
$q_{t_it_j}=a_kq_k$. At most one $a_k$ is zero by pairwise generic
independence and nondegeneracy of the pairing. The Gram determinant
of three vectors in rank two gives
\begin{equation}\label{gram}
 (1+2a_1a_2a_3)q_1q_2q_3
                  =a_1^2q_1^3+a_2^2q_2^3+a_3^2q_3^3 .
\end{equation}

If $\ker(t_1-t_2)=B_i$, all three $q_j$ descend to sections of one
degree-four bundle on $X_i$, since the characters agree on $B_i$.
They define a nondegenerate irreducible plane curve by \eqref{gram}.
When all $a_k$ are nonzero the cubic is a diagonal rescaling of
$x^3+y^3+z^3-3\lambda xyz=0$. For $\lambda^3=1$ it splits into lines,
and otherwise it is smooth. Both cases are impossible, the second
because $q(X_i)=0$. If one coefficient vanishes, after rescaling we
get $xyz=x^3+y^3$. This irreducible curve has rational normalization
with hyperplane class of degree three. Resolve the rational map.
The moving part is linearly equivalent to three fibers over $\PP^1$.
Pushing down gives $4=\deg F_0+3\deg A_0$ for the fixed divisor $F_0$
and the image $A_0$ of a general fiber. Distinct general fibers still
give distinct divisors downstairs. This gives a degree-one bundle
with a pencil, again impossible.

If the kernel is $T$, the $t_i$ restrict to a common character $u$
on $T$. Choose a fixed point $y$ with fiber character $u$ on $2M$.
On the $S_3$-torsor above $y$, $T$ acts through a three-cycle
because $B$ acts freely on $\widetilde X$. Thus $\mathcal V_y$ has no $T$-invariants
and all $s_{t_i}$ vanish at $y$. The three $q_i$ and the three
$d_{t_it_j}$ for $i<j$ each exhaust the three weights restricting to
$2u$, by nonvanishing and Lemma~\ref{weights}. Other weights
automatically vanish there. Hence on the sign double cover
$f:D=\widetilde X/A_3\to Y$ the system $|4f^*M|$ has a base point above $y$.

But $4f^*M=K_D+f^*M$ and $f^*M$ is ample of square six. By Reider's
base-point theorem \cite{reider} an effective curve $C$ would have
$f^*M\cdot C=0$, or $f^*M\cdot C=1$ and $C^2=0$. The first violates
ampleness and the second makes $C^2+K_D\cdot C=3$, contrary to
adjunction. This excludes the last direction. Finally five points
without a collinear triple would give ten pairs, while each of four
directions accounts for at most two pairs.
\end{proof}

\subsection{Choice of the summands}
Pull $M$ to $\widetilde X$ and descend by $J\times B$ to a degree-one bundle
$L_0$ on $X$. Write $t\in \widehat B$ also for the associated character bundle
and $\tau$ for the bundle of the nontrivial character of $J$.
Use the convention in which tensoring a linearization by $t$ adds
$t$ to section weights. Thus $K_X=3L_0+\delta$.
For $s=0,1$ let
\[
 G_s=\{t\in \widehat B:L_0+s\tau+t\ \text{satisfies \eqref{good}}\},
 \qquad n_s=9-|G_s|.
\]
The two one-dimensional representations of $S_3$ restrict to opposite
signs on $J$ and the standard representation contains each sign once.
Put $A=L_0+s\tau+t$. Since $2\tau=0$, the pullback
of $K_X-A$ to $\widetilde X$ has underlying bundle pulled back from $2M$ on $Y$
and is twisted by the sign $s$ of $J$ and the character $\delta-t$
of $B$. Taking $J$-invariants in the regular representation of $S_3$
with this sign selects the indicated one-dimensional representation
and one copy of the standard representation. Taking $B$-invariants
therefore gives
\[
 H^0(X,K_X-A)=
 H^0(Y,2M+s\ve)_{t-\delta}\oplus
 H^0(Y,M^{\otimes2}\otimes \mathcal V)_{t-\delta}.
\]
Thus the second condition of \eqref{good} excludes exactly
$\delta+(D_s\cup S)$. For the first condition the corresponding formula
uses $M$ in place of $2M$ and weight $-t$. For fixed $s$ it excludes
at most one weight since the nine bundles have the same cube.

If $H^0(Y,M\otimes \mathcal V)\ne0$, choose an eigensection $u$. Its norm
is nonzero, so at least one of $(u,s_t)$ and $u\wedge s_t$ is nonzero
for each $t\in S$. These lie in the two spaces of cubics in
Lemma~\ref{weights}. Hence all $t\in S$ agree on $T$ and
$|S|\le2$ by Proposition~\ref{cap}. The weight of either nonzero
product is the weight of $u$ plus $t$, which restricts trivially
to $T$. Thus all such $t$ lie on one line parallel to $T^\perp$.

For the counts below, Lemma~\ref{sidon}(b) bounds the total size of
$D_0,D_1$ by four and each size by three. We count $S$ in both signs
and at most one first exclusion per sign.
\begin{itemize}
\item In the case just considered we get
$n_0+n_1\le4+2\cdot2+2=10$ and $n_0\le6$.
\item If the only degree-one sections are scalar and at least one
exists, their divisors on $X_{43}$ give at most one first exclusion
in total by the proof of Lemma~\ref{sidon}(a). By
Lemma~\ref{sidon}(d), $n_0+n_1\le2+2\cdot4+1=11$ and $n_0\le7$.
\item With no degree-one sections,
$n_0+n_1\le4+2\cdot4=12$ and $n_0\le7$.
\end{itemize}

We seek three elements of total sign zero with sum $\delta$. If
$|G_0|\ge4$, two of its elements lie on a line of direction $\delta$.
Order them as $t,t+\delta$ and use $t,t,t+\delta$. Otherwise, when
$n_0+n_1\le11$, we have $|G_0|+|G_1|\ge7$ and $2\le |G_0|\le3$.
If $|G_1|\ge5$ then $G_1+G_1=\widehat B$ by intersection of $G_1$ with
any translate of $-G_1$. For $|G_0|=3$, $|G_1|=4$ the sumset
$G_1+G_1$ has at least seven elements. If $G_1$ contains a line,
take the sums on that line, the sums with the fourth point and its
double. Otherwise the four doubles and the three sums of one point
with the others are distinct. Thus $G_0+G_1+G_1=\widehat B$.

It remains to consider equality $n_0+n_1=12$. In this case
$|S|=4$, $|D_0|+|D_1|=4$, and $S$ is disjoint from $D_0\cup D_1$.
Only $(|D_0|,|D_1|)=(3,1)$ remains by Lemma~\ref{sidon}(b)--(c) and the
case $|G_0|\ge4$. Set $R=\widehat B\setminus S$. The four points of $S$ form
a parallelogram. Indeed two of the six pairs have the same direction,
and are disjoint by Proposition~\ref{cap}. Translating the center to
zero we can write
\[
      S=\{\pm e,\pm f\},\qquad
      R=\{0,\pm u,\pm v\},\qquad u=e+f,\quad v=e-f
\]
for independent $e,f$. If $0\in D_0$, write $D_0=\{0,u,v\}$ after
changing signs. The double of either possible fourth point $-u$ or
$-v$ is a pair sum in $D_0$, forbidden by Lemma~\ref{sidon}(a). Hence
we may take $D_0=\{u,-u,v\}$. The remaining singleton is $D_1=\{-v\}$
since zero is again forbidden. Now $R\setminus D_0=\{0,-v\}$ and
$R\setminus D_1=\langle u\rangle\cup\{v\}$. Adding the first set
to two copies of the second gives all of $\widehat B$. This remains true
after undoing the common translations, since translating three
summands by the same character changes their sum by zero. Thus
$G_0+G_1+G_1=\widehat B$ also
in the equality case. The three selected twists cancel the two
signs and sum to $\delta$. This gives the required bundles on plane 45.

\begin{proof}[Proof of Theorem~\ref{main}]
The table in \S\ref{classification} lists every conjugate pair once.
Keum's theorem \cite[Theorem~0.1]{keum} and
\S\S\ref{nine}--\ref{triple} give a cubic root $L$ with
$h^0(2L)=0$ for the $46$ pairs in the first nine rows.
By \eqref{good} the bundle $L$ is acyclic, so we take all three
summands equal to $L$. Sections~\ref{free} and~\ref{last} give
three acyclic summands of degree one for the remaining four pairs.
In every case the three backward Ext spaces vanish by \eqref{good}
and duality, as required.
\end{proof}

\begin{remark}
By the preprint of Lin and Zhang \cite[Theorem~5.3(2)]{lz},
a $\CC$-linear exact equivalence of the right orthogonals
of two such triples implies an isomorphism of the surfaces. Taking
one collection per surface therefore gives one hundred pairwise
inequivalent $\CC$-linear triangulated categories.
\end{remark}

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/07/README.md}{computational supplement on GitHub} provides supplementary checks of the partition into conjugate pairs and the character sums for pair 45.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, drafting and revising the manuscript, and writing and testing the code for the supplementary checks.\par
}

\end{document}